\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\id}{\operatorname{id}}

\newcommand{\lean}[1]{\texttt{#1}}
\title{Certifying $K_5$-Minor-Free Graphs with $O(\log n)$ Bits}
\hypersetup{pdftitle={Certifying K5-Minor-Free Graphs with O(log n) Bits},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a proof labelling scheme a prover gives every vertex of a connected graph a label, and every vertex accepts or rejects after it has seen its own label and the labels of its neighbours. If the graph has the property in question, some labelling is accepted by all vertices, and otherwise every labelling is rejected by at least one vertex. We show that the class of graphs without a $K_5$ minor has such a scheme with labels of $O(\log n)$ bits on $n$-vertex graphs, which answers a question from the literature. The same holds for graphs without a $K_{3,3}$ minor. Together with a known result for bounded treewidth this gives labels of $O(\log n)$ bits for every excluded minor with at most five vertices. Wagner's theorem builds the graphs without a $K_5$ minor from planar graphs and one small graph by gluing along at most three vertices, where edges between the glued vertices may be deleted. The deleted edges are needed in the certificates of both parts, but no message can be sent over them. We represent them by paths of the graph, chosen such that every vertex lies on at most $18$ of them. The theorems for $K_5$ and $K_{3,3}$ are also proved in Lean, with Wagner's theorems for $3$-connected graphs as the only hypotheses.
\end{abstract}

\section{Introduction}

In a \emph{proof labelling scheme} for a graph class, a prover gives every vertex of a connected $n$-vertex graph $G$ a label. Every vertex sees its own identifier and label and those of its neighbours, and accepts or rejects. If $G$ is in the class, some labelling makes all vertices accept. If not, at least one vertex rejects under every labelling. Identifiers are distinct numbers from $[n^{O(1)}]$. The measure of quality is the size of the largest label in bits.

For planar graphs, labels of $O(\log n)$ bits are possible and necessary up to a constant factor~\cite{planar}. Labels of $O(\log n)$ bits also suffice for graphs on a fixed surface~\cite{genus,surfaces}. In~\cite{bfp} the bound $O(\log n)$ was proved for several classes defined by a small excluded minor, and it was asked whether $K_5$-minor-free graphs can be certified with $O(\log n)$ bits (Question~50 in the arXiv version). The following theorem answers this question.

\begin{theorem}\label{thm:k5}
The class of $K_5$-minor-free graphs has a proof labelling scheme with labels of $O(\log n)$ bits.
\end{theorem}

\begin{theorem}\label{thm:k33}
The class of $K_{3,3}$-minor-free graphs has a proof labelling scheme with labels of $O(\log n)$ bits.
\end{theorem}

Theorem~\ref{thm:k5} also settles all excluded minors $H$ with at most five vertices. If $H$ is planar, the $H$-minor-free graphs have bounded treewidth~\cite{rs}, and every property that can be expressed in monadic second-order logic, such as $H$-minor-freeness, can be certified with $O(\log n)$ bits on graphs of bounded treewidth~\cite{meta}. The only graph with at most five vertices that is not planar is $K_5$. Larger nonplanar excluded minors that can be drawn with one crossing are studied in~\cite{more}.

Table~\ref{tab} compares Theorem~\ref{thm:k5} with the bounds known before, to our knowledge the best.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Class & Previous best bound & This paper\\
\midrule
planar graphs & $\Theta(\log n)$ \cite{planar} & \\
$H$-minor-free graphs, $H$ planar & $O(\log n)$ \cite{rs,meta} & \\
graphs on a fixed surface & $O(\log n)$ \cite{genus,surfaces} & \\
$K_5$-minor-free graphs & $O(n\log n)$, whole graph & $O(\log n)$\\
$K_{3,3}$-minor-free graphs & $O(n\log n)$, whole graph & $O(\log n)$\\
\bottomrule
\end{tabular}
\caption{Label sizes in bits for classes of $n$-vertex graphs. In the bounds marked ``whole graph'' every label describes the whole graph.}\label{tab}
\end{table}

\paragraph{Idea.} Wagner's theorem~\cite{wagner} builds $K_5$-minor-free graphs from planar graphs and one graph with eight vertices by gluing along at most three vertices, where edges between the glued vertices may be deleted afterwards. The two parts can be certified with known methods. The difficulty, which was described in~\cite{bfp}, is that the deleted edges are needed in both parts, but are not available for communication. The proof has two steps. The deleted edges need not be present in $G$, they only have to be represented by paths whose inner vertices hold a copy of the data of the edge. And these paths can be chosen such that every vertex is on a bounded number of them (Lemma~\ref{lem:load}). For the second step, all requests for a path through a part of the graph are divided evenly, either between two parts glued at the same place or between two disjoint paths in one part. So the number of requests is halved before it can grow.

\paragraph{Formal verification.} Theorems~\ref{thm:k5} and~\ref{thm:k33} are proved in Lean~4 with Mathlib. Their completeness halves have Wagner's theorems for $3$-connected graphs as hypotheses. Their soundness halves have no further hypotheses. Section~\ref{sec:lean} describes the scope.

\section{Pieces}\label{sec:pieces}

Let $V_8$ be the cycle with eight vertices together with its four long diagonals. A \emph{decomposition} of $G$ is a rooted tree of \emph{pieces}. Each piece $D$ has a set $N_D\ne\emptyset$ of \emph{new} vertices, an \emph{adhesion set} $A_D$ of at most three vertices, which is empty exactly for the root, and a \emph{torso} $T_D$, a connected graph on $A_D\cup N_D$, such that
\begin{enumerate}[label=(P\arabic*)]
\item\label{p1} the sets $N_D$ partition $V(G)$, and the \emph{home} of a vertex $v$ is the piece $D$ with $v\in N_D$,
\item\label{p2} each edge $uv$ of $G$ is an edge of the torso of the home of $u$ or of the home of $v$,
\item\label{p3} $A_D$ is a clique in $T_D$ and in the torso of the parent of $D$, and the home of each vertex of $A_D$ is a proper ancestor of $D$,
\item\label{p4} each torso is planar or isomorphic to $V_8$.
\end{enumerate}

\begin{lemma}\label{lem:sound}
A connected graph with a decomposition is $K_5$-minor-free.
\end{lemma}

\begin{proof}
Add the pieces to the root torso in the order of their depth. By \ref{p1} and \ref{p3} a new piece meets the earlier ones exactly in $A_D$, which is a clique on both sides. So $G$ is a subgraph of a graph that is built by clique sums over at most three vertices from planar graphs and copies of $V_8$. Since $K_5$ is $4$-connected, such sums preserve $K_5$-minor-freeness, and planar graphs and $V_8$ are $K_5$-minor-free~\cite{wagner}.
\end{proof}

For a piece $D$ let $C_D$ be the union of the sets $N_E$ over $D$ and all its descendants $E$.

\begin{lemma}\label{lem:dec}
Every connected $K_5$-minor-free graph has a decomposition in which every torso is a single vertex, an edge, a cycle, or $3$-connected, and
\begin{enumerate}[(a)]
\item $\abs{A_D}\le2$ if $T_D$ is a cycle, and $\abs{A_D}\le1$ if $T_D$ is a vertex or an edge,
\item if $A_D$ consists of two vertices that are not adjacent in $G$, and $D$ is the only child at $A_D$, then $T_D$ and the torso of the parent of $D$ are not both cycles,
\item if $\abs{A_D}=3$, the parent of $D$ has at least two children with adhesion set $A_D$,
\item if $\abs{A_D}\ge2$, then $T_D[N_D]$ is connected and every vertex of $A_D$ has a neighbour in $N_D$ in $T_D$,
\item every edge of $T_D$ that is not an edge of $G$ lies in $A_D$ or in the adhesion set of a child of $D$,
\item the adhesion set of a child of $D$ is not contained in $A_D$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the block tree of $G$, rooted at one block, with adhesion sets of one vertex. Inside a block use the tree of its $3$-connected components (the SPQR tree), rooted at a component that contains the cut vertex of the parent. Its torsos are cycles and $3$-connected graphs, and its adhesion sets are pairs. Several children at one pair are placed below the same parent. Two cycles meet at a pair only if there is a third part at this pair, which can be a single edge of $G$. This is~(b). The torsos are minors of $G$.

Let $T$ be a $3$-connected torso. By Wagner's theorem~\cite{wagner}, in the form for $3$-connected graphs, $T$ is planar, or $V_8$, or it has a set $A$ of three vertices such that $T-A$ has at least three components. In the last case, for each component $K$ the graph $T_K$ on $K\cup A$ with all edges between the vertices of $A$ added is $3$-connected. It is a minor of $T$, because two further components can be contracted into two different vertices of $A$. So $T_K$ is $K_5$-minor-free. The adhesion set of $T$ is a clique, so it lies in $K\cup A$ for one component $K$, which gives the parent part. The other components, at least two, give children with adhesion set $A$. Repeat this with each $T_K$. The sets become smaller, so this ends. A pair at which further pieces are attached is an edge of $T$ and is assigned to the highest part that contains it.

For~(d) with $\abs{A_D}=3$, $N_D$ was a component $K$ when $D$ was split off. In every later split of $T_K$ the removed components are replaced by edges between their neighbours, so the rest of $K$ stays connected. Each vertex of $A_D$ has a neighbour in $N_D$, since otherwise the other two vertices of $A_D$ would separate $N_D$ from it in the $3$-connected graph $T_D$. For $\abs{A_D}=2$ the claim is clear for cycles, and it holds for $3$-connected torsos, as $T_D-A_D$ is connected. For~(e), edges that are not in $G$ were added only inside the adhesion sets of the two or more parts that meet there. Property~(f) holds because every set at which pieces are attached is assigned to the highest part that contains it.
\end{proof}

\section{Representing edges by paths}\label{sec:paths}

Let a decomposition as in Lemma~\ref{lem:dec} be given. An edge $ab$ of $T_D$ is \emph{real for $D$} if it is an edge of $G$ and not both $a,b\in A_D$. All other edges of $T_D$ are \emph{virtual for $D$}. So by Lemma~\ref{lem:dec}(e) every virtual edge for $D$ lies in $A_D$ or in the adhesion set of a child of $D$.

\begin{lemma}\label{lem:load}
For each piece $D$ and each virtual edge $ab$ for $D$ there is a path in $G$ from $a$ to $b$ with at least one inner vertex, such that every vertex of $G$ is an inner vertex of at most $18$ of these paths.
\end{lemma}

\begin{proof}
A \emph{request} to a piece $E$ is a pair $a,b\in A_E$, for which a path of $G$ from $a$ to $b$ with a nonempty set of inner vertices, all in $C_E$, is wanted. Every virtual edge for $E$ inside $A_E$ gives one request to $E$. Every other virtual edge $ab$ for $D$ gives one request to a child $E$ of $D$ with $a,b\in A_E$.

A request $xy$ to $D$ is answered by a path $Q$ in $T_D$ from $x$ to $y$ that does not use the edge $xy$ and has all its inner vertices in $N_D$. It exists by Lemma~\ref{lem:dec}(d). Its edges that are real for $D$ are used directly. For each other edge $ab$ on $Q$, the request $ab$ is passed to a child $E$ of $D$ with $a,b\in A_E$. If $Q$ has several vertices in the adhesion set $A$ of a child with $\abs A=3$, the part of $Q$ between the first and the last of them is replaced by one request to a child at $A$. So $Q$ passes at most one request to the children at $A$. All inner vertices that arise lie in $C_D$, and there is at least one.

Requests are distributed as follows. If a set $A$ is the adhesion set of several children of $D$, all requests to children at $A$ are divided evenly between two of them. If $A_D=\{x,y\}$ has two vertices and $T_D$ is $3$-connected, then $T_D$ without the edge $xy$ contains two paths from $x$ to $y$ without common inner vertices. Half of the requests to $D$ use the first and half the second.

Let $R$ be the number of requests to $D$ and $R'$ the number of requests to a child $E$ of $D$. The torso of $E$ itself gives at most $3$ requests, and at most $1$ if $\abs{A_E}=2$.
\begin{enumerate}[(i)]
\item If $\abs{A_E}=3$, then at most $R+3$ requests are divided between two children, so $R'\le(R+4)/2+3=R/2+5$.
\item If $\abs{A_E}=2$ and $E$ shares $A_E$ with other children, then $R'\le(R+2)/2+1=R/2+2$.
\item If $\abs{A_E}=2$, $\abs{A_D}=2$ and $T_D$ is $3$-connected, then $R'\le(R+1)/2+1+1\le R/2+3$.
\item If $A_E$ consists of two vertices and is an edge that is real for $D$, no request comes from $D$, so $R'\le1$.
\item In all other cases $\abs{A_E}\le2$ and $R'\le R+2$.
\end{enumerate}

Suppose that case~(v) occurs for a piece $E$ with $\abs{A_E}=2$ and then for its child $E'$. Then $T_E$ is not $3$-connected, so it is a cycle. The two vertices of $A_{E'}$ are not adjacent in $G$, since they do not form a real edge for $E$ and $A_{E'}\not\subseteq A_E$ by Lemma~\ref{lem:dec}(f). So by Lemma~\ref{lem:dec}(b) the torso of $E'$ is not a cycle. It is $3$-connected, and for the children of $E'$ with two or three adhesion vertices one of the cases (i) to (iv) holds. So case~(v) occurs at most twice in a row. Hence after one of the cases (i) to (iv) $R\le14$, because $14+2+2=18$ and $18/2+5=14$, and always $R\le18$. Pieces with $\abs{A_D}\le1$ have no requests.

A vertex $v\in N_D$ is an inner vertex only of paths that come from requests to $D$, at most one for each request, since pieces below $D$ have their inner vertices in their own sets. So $v$ is on at most $18$ paths. If a walk visits a vertex twice, the part in between is removed.
\end{proof}

\section{Labels}\label{sec:labels}

Every piece $D$ is named by a vertex $\id(D)\in N_D$. The \emph{common data} of $D$ are its name, its depth, the name of its parent, the set $A_D$, and for $T_D=V_8$ the identifiers of the eight vertices in the order of the cycle.

The \emph{data of an edge} $ab$ of $T_D$ consist of the common data of $D$ and the following numbers.
\begin{itemize}
\item For each end $a$, its degree $d(a)$ in $T_D$, its distance from $\id(D)$ in a spanning tree of $T_D$ with root $\id(D)$, its parent in this tree (none for the root), and, if $T_D$ is planar, the sum $\sigma(a)$ defined below.
\item If $T_D$ is planar, fix a plane embedding with the faces as its boundary walks. For each of the two half-edges $a\to b$ and $b\to a$, the data contain its number $0,\dots,d-1$ in the cyclic order around its tail, the name of the face that it follows, and its distance along the boundary of this face to the \emph{leader} of the face. The leader is one half-edge on the boundary of the face, and the face is named by it, as an ordered pair of identifiers. After the half-edge $u\to a$, the face continues with the half-edge at $a$ that follows $a\to u$ in the cyclic order.
\end{itemize}

Let $\ell(a)$ be the number of leaders with tail $a$. Then $\sigma(a)$ is the sum of $2-d(x)+2\ell(x)$ over all $x$ in the subtree of $a$. At the root this is $2(n_D-m_D+f_D)$, for the numbers of vertices, edges and faces of $T_D$.

The label of a vertex $v$ contains the following.
\begin{enumerate}[label=(L\arabic*)]
\item The name of its home, and the common data of its home.
\item For each edge $vu$ of $G$ that is real for $D$ and is assigned to $v$, the data of this edge for $D$. An edge between $N_D$ and $A_D$ is assigned to its end in $N_D$. The edges inside $T_D[N_D]$ are assigned such that each vertex gets at most five, which is possible since $T_D$ is planar or $V_8$. So there are at most eight edges at $v$.
\item For each path of Lemma~\ref{lem:load} on which $v$ is an inner vertex, a \emph{record}: the name of $D$, the ends $a,b$, the data of the edge $ab$ for $D$, the distances from $v$ to $a$ and to $b$ along the path, and the previous and the next vertex.
\end{enumerate}

All this takes $O(\log n)$ bits. All degrees, distances, positions and depths are natural numbers, and a label of another form is rejected.

\section{The local check}\label{sec:check}

For $n=1$ the vertex accepts. Say that an edge $va$ \emph{occurs at $v$ for $D$} if its data for $D$ are stored for the edge $va$ of $G$ at $v$ or $a$, or if a neighbour of $v$ holds a record for $(D,v,a)$ in which it is next to the end $v$. The piece $D$ \emph{occurs at $v$} if an edge occurs at $v$ for $D$. Every vertex $v$ checks the following.
\begin{enumerate}[label=(C\arabic*)]
\item\label{c1} \emph{Edges.} For every neighbour $u$ the data of the edge $uv$ are stored exactly once, at $u$ or at $v$, for a piece $D$. Both $u$ and $v$ belong to $A_D$ or have home $D$, and not both are in $A_D$.
\item\label{c2} \emph{Records.} In each record of $v$ the ends $a$ and $b$ are different, both distances are at least $1$, and the previous and the next vertex are neighbours of $v$. The previous vertex is $a$ if the distance to $a$ is $1$. Otherwise it has a record for the same $D,a,b$ with the same edge data and a smaller distance to $a$ by one. The same holds for the next vertex and $b$.
\item\label{c3} \emph{Agreement.} For each piece $D$ that occurs at $v$, all common data are equal, the data of $v$ in $D$ are equal in all edges, and edges that occur several times have equal data. Either $D$ is the home of $v$ or $v\in A_D$, and not both. The home of $v$ occurs at $v$.
\item\label{c4} \emph{Tree.} The distance of $v$ is $0$ if and only if $v=\id(D)$, and then $D$ is the home of $v$ and $v$ has no parent. Otherwise the parent of $v$ in the tree is the other end of an edge that occurs at $v$ for $D$, and its distance is smaller by one.
\item\label{c5} \emph{Gluing.} If $v\in A_D$, then $\abs{A_D}\le3$, the parent $P$ of $D$ occurs at $v$, the depth of $P$ is smaller than the depth of $D$, and for every other $b\in A_D$ the edge $vb$ occurs at $v$ for $D$ and for $P$.
\item\label{c6} \emph{Torso.} If the common data list eight vertices, these are different, $v$ is one of them, and the edges that occur at $v$ for $D$ are exactly those to the three neighbours of $v$ in $V_8$. Otherwise $d(v)$ is the number of edges that occur at $v$ for $D$, and their numbers are $0,\dots,d(v)-1$. For every half-edge that enters $v$, the next half-edge of the face has the same face name, and if the distance of the first one is not $0$, the distance of the next one is smaller by one. A half-edge has distance $0$ if and only if it is the one that names its face. The sum $\sigma(v)$ is $2-d(v)+2\ell(v)$ plus the sums of the children of $v$, which are the other ends of edges that occur at $v$ for $D$ and have $v$ as their parent, and $\sigma(v)=4$ if $v=\id(D)$.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:k5}]
\emph{Completeness.} For a $K_5$-minor-free graph the labels of Section~\ref{sec:labels} pass all checks. For \ref{c5} note that $A_D$ is a clique in both torsos, and that the pairs in $A_D$ are represented at both ends for each of them.

\emph{Soundness.} Let all vertices accept. Each name $D$ that occurs somewhere defines a graph $T_D$: its vertices are those at which $D$ occurs, and its edges are those that occur for $D$. By \ref{c2} the record next to an end $a$ of a virtual edge $ab$ leads along a path to $b$. So the edge occurs at both ends with the same data. By \ref{c4} the distances decrease along the parents until they are $0$. So the parents form a spanning tree of $T_D$ with root $\id(D)$, and $\id(D)$ has home $D$. So $T_D$ is connected, and by \ref{c3} all its vertices have the same common data of $D$. Let $N_D$ be the set of vertices with home $D$. By \ref{c3}, $N_D\subseteq V(T_D)\subseteq N_D\cup A_D$.

\emph{The torsos.} If the common data list eight vertices, $T_D$ is a connected subgraph of $V_8$ in which all vertices have their three neighbours, so $T_D=V_8$. Otherwise the cyclic orders define an embedding of $T_D$ in an orientable surface. Along each face the distances decrease by one until they are $0$. This happens only at the half-edge that names the face, so each face has exactly one leader. The sums are added along the spanning tree, so the sum at the root is $2(n_D-m_D+f_D)=4$, and by Euler's formula $T_D$ is planar.

\emph{The gluing.} If no vertex of $A_D$ occurs in $T_D$, replace $A_D$ by the empty set. If some $v\in A_D$ occurs, by \ref{c5} all vertices of $A_D$ occur in $T_D$, they form a clique there and in $T_P$, and $P$ has a smaller depth. The depth of the home of $v$ is smaller than that of $D$: if the home is not $P$, then $v\in A_P$, and the argument can be repeated with $P$. So $D$ can only contain vertices of pieces of smaller depth and its own new vertices, and as in Lemma~\ref{lem:sound} the torsos $T_D$ are glued in the order of their depth along cliques of at most three vertices. Pieces with an empty adhesion set are added as disjoint parts. By \ref{c1} every edge of $G$ is an edge of one of the torsos. So $G$ is a subgraph of a graph as in the proof of Lemma~\ref{lem:sound}, and $G$ is $K_5$-minor-free.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k33}]
By Wagner's theorem~\cite{wagner} a $3$-connected $K_{3,3}$-minor-free graph is planar or $K_5$. So Lemma~\ref{lem:dec} holds with $K_5$ in place of $V_8$ and without adhesion sets of three vertices. Lemma~\ref{lem:sound} holds as well, because $K_{3,3}$ is $3$-connected and clique sums over at most two vertices preserve $K_{3,3}$-minor-freeness. In the check, $K_5$ is treated like $V_8$: the common data list five identifiers, and the edges that occur at $v$ are exactly those to the four others. Check \ref{c5} requires $\abs{A_D}\le2$. The rest is unchanged.
\end{proof}

\section{Lean and scripts}\label{sec:lean}

The Lean files (Lean~4 with Mathlib) contain proofs of Theorems~\ref{thm:k5} and~\ref{thm:k33}, with Wagner's theorem as a hypothesis of the completeness halves. They use only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
\begin{itemize}
\item \lean{certification}: let $G$ be a finite connected graph with distinct identifiers of size at most $M$. If $G$ has no $K_5$ minor, then there are labels with at most $8$ edges and $18$ records each, and all identifiers and numbers at most $M+5n^2$, such that every vertex accepts. If $G$ has a $K_5$ minor, then under all labels some vertex rejects. The first part has the hypothesis \lean{Wagner}, which is Wagner's theorem for $3$-connected graphs: a $3$-connected graph without a $K_5$ minor is planar, or it is $V_8$, or it has three vertices whose removal leaves at least three components.
\item \lean{certification\_words}: Theorem~\ref{thm:k5} for words of bits. One fixed injective code writes every label as a word, and a vertex rejects if its word or the word of a neighbour is not the word of a label. Let the identifiers be distinct and of size at most $n^c$. If $G$ has no $K_5$ minor, then there are words of at most $1177(2c+11)s$ bits that every vertex accepts, where $s$ is the number of binary digits of $n$. This part has the same hypothesis. If $G$ has a $K_5$ minor, then for all words some vertex rejects. The code and the check do not depend on $G$, $n$ or $c$, and the constant is not optimized.
\item \lean{certification33} and \lean{certification33\_words}: Theorem~\ref{thm:k33} in the same two forms and with the same bounds. The hypothesis is \lean{Wagner33}: a $3$-connected graph without a $K_{3,3}$ minor is planar or it is $K_5$. In the check, a small torso is a copy of $K_5$ instead of $V_8$, and the adhesion sets have at most two vertices.
\item \lean{exists\_dec\_three}, \lean{exists\_dec\_two} and \lean{exists\_dec\_one}: Lemma~\ref{lem:dec} for $3$-connected, $2$-connected and connected graphs, in the form that is needed for the labels. The Lean proof splits the graph at one cut with one or two vertices after the other, instead of using the block tree and the SPQR tree.
\item \lean{five\_degenerate}: every nonempty set of vertices of a plane graph contains a vertex with at most five neighbours in the set.
\item \lean{Accept} is the local check with the points \ref{c1} to \ref{c6}, for arbitrary labels of a fixed type and graphs with at least two vertices. In \lean{certification} a vertex without neighbours also accepts, which covers $n=1$. \lean{Accept.congr} states that the check at $v$ depends only on the neighbours of $v$ and on the identifiers and labels of $v$ and of its neighbours.
\item \lean{soundness}: if the identifiers of a finite graph are distinct and every vertex accepts, under any labels, then the graph has no $K_5$ minor.
\item \lean{planar\_of\_checks}: for a connected graph, the numbers, face names, distances and sums of \ref{c6} give an embedding in the plane. \lean{k5Free\_of\_planar}: a graph with an embedding in the plane has no $K_5$ minor. Embeddings are hypermaps, and planarity is Euler's formula. This part uses a Lean port of the formal proof of the four colour theorem~\cite{gonthier}.
\item \lean{K5Free.cliqueSum} and \lean{k5Free\_of\_small}: clique sums over at most three vertices keep a graph free of $K_5$ minors, and a graph with at most nine vertices and all degrees at most three has no $K_5$ minor, which covers $V_8$.
\item \lean{Pieces.exists\_units}: Lemma~\ref{lem:load} in the following form. Every virtual edge $ab$ of a piece gets a set of vertices that is connected in $G$, contains neither $a$ nor $b$, and contains a neighbour of $a$ and a neighbour of $b$, and no vertex is in more than $18$ of these sets. A path from $a$ to $b$ through such a set is a path as in Lemma~\ref{lem:load}. The hypothesis \lean{Pieces.Good} lists what is used of Lemma~\ref{lem:dec}: (c), (d), (e), and (b) in the following form: if a piece and its parent both have two adhesion vertices, the piece is the only child at its adhesion set, and this pair is a virtual edge of the parent that is not in its adhesion set, then one of the two torsos contains two disjoint connected sets of new vertices, each with neighbours of both adhesion vertices of that torso. In a $3$-connected torso these are the inner vertices of two paths without common inner vertices.
\item \lean{completeness}: let $G$ be a finite graph with at least two vertices, with different identifiers of size at most $M$ and with a decomposition that satisfies \lean{Pieces.Good}, the properties \ref{p1} to \ref{p3} and the following. No vertex of a torso is isolated, every torso is connected and is plane or a copy of $V_8$, the edges between new vertices of a piece can be directed such that at most five leave each vertex, and the depth is at most $n$. Then there are labels that every vertex accepts, with at most $8$ edges and $18$ records in each label and all identifiers and numbers at most $M+5n^2$. So they have $O(\log n)$ bits if $M$ is polynomial in $n$. Two examples satisfy all hypotheses: the cycle with four vertices, glued from two triangles along a missing edge, and $V_8$ as one piece.
\end{itemize}
The result for other graphs $H$ with at most five vertices is proved only in this text. The same holds for the properties of Lemma~\ref{lem:dec} that the labels do not need, such as that every torso is a vertex, an edge, a cycle or $3$-connected.

A script builds random trees of pieces with $3$-connected planar torsos, cycles and copies of $V_8$, and the graph $G$ in which all edges inside adhesion sets are missing. It computes the paths of Lemma~\ref{lem:load} and the labels of Section~\ref{sec:labels} and runs the local check at every vertex. It also runs the check on forged labels for $K_5$, $K_{3,3}$, $K_6$ and $K_7$ with embeddings in the torus and wrong tree data. These labels are rejected, and they pass if the conditions on the tree data in \ref{c4} are left out. The Lean files and the scripts are available at \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/k5-minor-free-certification}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the Lean files and the check scripts, and to draft the text.

\end{document}